\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={On the critical exponent conjecture for the Riesz projection on polytori},
  pdfauthor={Ren Hu},
  pdfsubject={Fourier analysis and Hardy spaces},
  pdfkeywords={Riesz projection, critical exponent, polytorus, Hardy space,
    subharmonic minorant, geometric mean}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}

\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}

\newcommand{\iu}{\mathrm i}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\crit}{\mathfrak p}
\newcommand{\qmin}{\mathfrak q}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rp}{P_{+}^{(d)}}
\newcommand{\en}{\mathcal E}
\newcommand{\defct}{\mathcal D}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\paperdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\preprintid}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\title[The critical exponent conjecture for the Riesz projection]
  {On the critical exponent conjecture for the Riesz projection on polytori}

\author[Ren Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
  Great Bay University, University Road No. 16, Dongguan 523000, China}
\address[Ren Hu]{Tsinghua Shenzhen International Graduate School,
  Tsinghua University, Xili University Town, Nanshan District,
  Shenzhen 518055, Guangdong, China}
\email{\href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}}

\date{}

\begin{document}

\begin{abstract}
Let $P$ be the Riesz projection onto the nonnegative orthant on the $d$-dimensional torus with normalized Haar measure. Iterating the sharp one-variable contraction gives the output exponent $a_d(q)=2+2(q-2)/(2+d(q-2))$, with $a_d(\infty)=2+2/d$. We prove that for $d\ge3$, $2d/(d+1)\le q\le\infty$ and $q\ne2$, there exist finite exponents $1<u<q$ and $a_d(q)<v<u$ such that $\|Pf\|_v\le\|f\|_u$ for all $f\in L^u$. This disproves the higher-dimensional critical exponent formula conjectured by Brevig, Llinares and Seip. In three variables the critical output exponent at input four exceeds $5/2$, and the infimum of admissible input exponents is less than $3/2$. We use a quantitative Laplacian estimate for the Fu--Li minorant to control the tails of each coordinate projection. A slice-wise application of Jensen's formula recovers the cancellation needed below exponent two. Varying the intermediate exponent then gives a uniform deficit estimate. Duality yields the result above two. A formal verification of the main results in Lean is also provided.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

On a probability space, decreasing the output exponent makes a norm inequality easier to satisfy. For the Riesz projection the question is how large the output exponent can be if the norm of the operator must remain one. On the circle the sharp answer is known. Applying it to one coordinate at a time on a product of circles gives a natural candidate for the sharp exponent. This procedure is sharp in two variables. We show that in every higher finite dimension it leaves room to improve both exponents simultaneously, except at the orthogonal projection on $L^2$.

Let $m_d$ be normalized Haar measure on $\T^d$. We use $\E$ for integration against this probability measure, with the dimension understood. The Riesz projection $\rp$, also denoted by $P$ when $d$ is fixed, acts on trigonometric polynomials by
\[
  Pf(z)=\sum_{\alpha\in\N_0^d}\widehat f(\alpha)z^\alpha,\qquad
  \widehat f(\alpha)=\int_{\T^d} f(z)\overline{z^\alpha}\,\dd m_d(z).
\]
Thus a frequency is retained precisely when \emph{every} coordinate is nonnegative. Write $R_j$ for the projection imposing this condition on coordinate $j$ alone. Then $P=R_1\cdots R_d$, in any order. For $1<q<\infty$ we use the bounded extension to $L^q$ and for $q=\infty$ the restriction of the $L^2$ projection.

For $s>0$ put $M_s(f)=(\E|f|^s)^{1/s}$, and let $M_\infty(f)$ denote the essential supremum of $|f|$. The limiting mean at zero is
\[
 M_0(f)=\exp(\E\log|f|),\qquad \exp(-\infty)=0 .
\]
We use $\norm{f}_s$ interchangeably with $M_s(f)$ for positive $s$, including the quasi-norms below one. Following Brevig, Llinares and Seip~\cite{BLS}, we write
\begin{align}
 \crit_d(q)&=\sup\{p\ge0:M_p(Pf)\le M_q(f)\text{ for all }f\in L^q(\T^d)\},
 \label{eq:critical}\\
 \qmin(d)&=\inf\{q\ge1:\crit_d(q)\ge0\} . \label{eq:qmin}
\end{align}
For functions with a finite positive moment the positive part of $\log|f|$ is integrable. Thus $M_0(f)=0$ if the negative part has infinite integral, in particular if $f$ vanishes on a set of positive measure. We have $M_0(f)\le M_s(f)$ for $s>0$ by Jensen's inequality.

An empty set in \eqref{eq:critical} has supremum $-1$ by convention. All positive assertions in this paper have input exponent strictly greater than one. For $d\ge2$ the failure at $q=1$ is already witnessed by bounded functions with a polynomial projection, as we recall in Section~\ref{sec:upper}. Thus our use of \eqref{eq:qmin} does not require an endpoint boundedness assertion for the product projection on $L^1$.

\subsection{The question and the answer}

Set
\begin{equation}\label{eq:curve}
 q_0(d)=\frac{2d}{d+1},\qquad
 a_d(q)=2+\frac{2(q-2)}{2+d(q-2)}
 \quad(q_0(d)\le q<\infty),\qquad
 a_d(\infty)=2+\frac2d .
\end{equation}
For $q>q_0(d)$, $a_d(q)$ is obtained by applying the map $b(t)=4(1-1/t)$ exactly $d$ times to $q$, with $b(\infty)=4$. At the left endpoint $a_d(q_0(d))=0$. To see the iteration law, observe that $2/(b(q)-2)=1+2/(q-2)$ away from $q=2$. We will also use $q'=q/(q-1)$ for $1<q<\infty$ and $\infty'=1$. The \emph{critical exponent conjecture for $d>1$} in \cite[p.~127]{BLS} asserts that
\begin{equation}\label{eq:conjecture}
 \crit_d(q)\stackrel{?}{=}
 \begin{cases}
  -1,&1\le q<q_0(d),\\
  a_d(q),&q_0(d)\le q\le\infty .
 \end{cases}
\end{equation}
The distinction between $-1$ and $0$ is important. In the second case with $q=q_0(d)$ the conjecture predicts contractivity for the geometric mean only.

\begin{theorem}\label{thm:main}
Let $d\ge3$ be finite. For each $q\in[q_0(d),\infty]$ with $q\ne2$ there are finite exponents $q_-,p_+$ such that
\begin{equation}\label{eq:rect}
 1<q_-<q,\qquad a_d(q)<p_+<q_-,\qquad
 \norm{Pf}_{p_+}\le\norm{f}_{q_-}
 \quad\text{for every } f\in L^{q_-}(\T^d).
\end{equation}
In particular, $\crit_d(q)>a_d(q)$ for all these $q$, and $\qmin(d)<q_0(d)$.
\end{theorem}

By monotonicity of the means, each pair in \eqref{eq:rect} gives the same inequality for every input exponent at least $q_-$ and every output exponent in $[0,p_+]$. At $q=q_0(d)$ this gives positive output exponents for an interval of inputs strictly below the proposed threshold. At $q=\infty$ it gives a finite input exponent even after increasing the proposed output exponent. At $q=2$ orthogonality gives contractivity, and strict monotonicity of the means of $1+z_1$, which $P$ fixes, excludes every larger output exponent.

\begin{corollary}\label{cor:range}
For $d\ge3$ and $q_0(d)\le q\le\infty$, $q\ne2$,
\[
 a_d(q)<\crit_d(q)\le 4-q',\qquad
 \frac43\le\qmin(d)<\frac{2d}{d+1},
\]
where $q'$ denotes the conjugate exponent. In particular,
\begin{equation}\label{eq:three}
 \frac52<\crit_3(4)\le\frac83,\qquad
 \frac83<\crit_3(\infty)\le3,\qquad
 \frac43\le\qmin(3)<\frac32 .
\end{equation}
\end{corollary}
The upper bounds on $\crit_d$ and the lower bound on $\qmin(d)$ come from the two-variable obstruction of \cite[Theorem~3]{BLS}. Section~\ref{sec:upper} gives a polynomial version, including the geometric mean. The strict inequalities in \eqref{eq:three} are existential. The exact higher-dimensional exponents remain undetermined by our argument.

\subsection{Context}

Marzo and Seip~\cite{MS} proved $\crit_1(\infty)=4$ and obtained multivariable bounds by iteration. Brevig, Ortega-Cerd\`a, Seip and Zhao~\cite[Conjecture~4 and Theorem~9]{BOSZ} proposed the single-circle formula and proved the necessary upper bound. Brevig, Llinares and Seip~\cite[Theorems~1 and~3, Corollary~4, Lemma~10]{BLS} settled the one-variable geometric-mean endpoint, obtained the sharp obstruction in two variables and explained how one-variable contractivity gives a lower bound in every dimension. Fu and Li~\cite[Theorem~1.1]{FL} established the one-variable contraction for $1<q<\infty$. Consequently \eqref{eq:conjecture} holds for $d=2$. The remaining sharpness question is stated explicitly in \cite[Section~1.2]{FL}.

Casta\~no-Mar\'in~\cite[Theorems~1 and~2]{CM} used strict subharmonicity of the Fu--Li minorant away from zero to classify the equality cases at the iterated exponents for $q>q_0(d)$, $q\ne2$. The same inner functions, multiplied by constants, give equality at every contractive pair. Hence equality cases alone do not locate the boundary of contractivity. Our proof uses the strict Laplacian estimate also at large arguments, where it controls how much of a small deficit can be carried by rare large values.

Konyagin, Queff\'elec, Saksman and Seip~\cite[Theorem~2.1 and Corollary~2.2]{KQSS} showed that $\crit_d(q)\to2$ as $d\to\infty$ for fixed $2<q\le\infty$. Our improvement depends on $d$ and $q$. It does not yield a dimension-independent gap or settle the separate weak critical exponent conjecture in \cite[Section~4]{BLS}.

\subsection{Why a gap is possible}

For the main argument take $d\ge3$ and $q_0(d)\le q<2$. The elementary inequality
\begin{equation}\label{eq:slack}
 4-q'-a_d(q)
 =a_2(q)-a_d(q)
 =\frac{(d-2)(q-2)^2}{(q-1)(2+d(q-2))}>0
\end{equation}
follows by subtracting the expressions in \eqref{eq:curve}. The number $4-q'$ occurs a second time, as the threshold for a quadratic form in the local variation of the means. At $p=a_2(q)$ the form has a null direction. In higher dimensions \eqref{eq:slack} gives a strictly negative form even for some $p>a_d(q)$. To turn this local fact into a uniform contraction we must also treat functions with large values on small sets. An $L^q$ bound with $q<2$ gives no uniform control of their second moments.

To explain how the proof uses the different coordinates, normalize $\|f\|_q=1$ and write $D_j=1-\E |R_jf|^{b(q)}$. We estimate the same quantity $(\E|Pf|^p-1)/p$ twice. The quadratic estimate in Proposition~\ref{prop:quad} has a negative term measuring the distance from constant modulus and from the range of $P$, with an error bounded by $C\sum_j D_j$. For the second estimate we put each coordinate first in the iteration and change the exponent after that step. Averaging over the choices of first coordinate gives a negative multiple of $\sum_j D_j$. The error in this estimate can be made small relative to the negative term in the first one. Theorem~\ref{thm:low} combines the estimates. Section~\ref{sec:dual} treats the upper range by duality. Appendix~\ref{app:four} proves the three-variable $L^4$ assertion directly.

\section{The scalar minorant and one-coordinate deficits}\label{sec:minor}

Here and below, constants may depend on the fixed dimension. We indicate other dependencies when uniformity is important. We work with trigonometric polynomials until we explicitly pass to general inputs.

\subsection{Bounded projections and approximation}

We use the classical M.~Riesz theorem in its locally uniform form. For an elementary proof of $\|P_+^{(1)}\|_{L^s\to L^s}\le\max(s,s')$, $1<s<\infty$, see Brevig~\cite[Lemma and Theorem]{Brevig}. Applying the estimate to slices and integrating gives the same bound for each $R_j$. Thus products of distinct coordinate projections and their complements are bounded on $L^s$ uniformly on compact subintervals of $(1,\infty)$. The extensions for different exponents agree on their common domains by density, since Haar measure is finite.

In particular, for $1<q<\infty$ and $0<p\le q$, it suffices to prove $M_p(Pf)\le M_q(f)$ for trigonometric polynomials. If $f_n\to f$ in $L^q$, then $Pf_n\to Pf$ in $L^q$, hence also in $p$-mean. When $p<1$ we use $\big||u|^p-|v|^p\big|\le |u-v|^p$ to pass to the limit.

\subsection{A quantitative form of strict subharmonicity}

We give the scalar calculation in some detail since both uniformity in the input exponent and growth at infinity will matter. We use the minorant of Fu and Li~\cite[Lemmas~2.1 and 3.1]{FL}. The strict positivity of its Laplacian away from zero is also recorded by Casta\~no-Mar\'in~\cite[Lemma~3]{CM}. We need a lower bound with explicit dependence on $|z|$.

\begin{lemma}\label{lem:envelope}
Let $1<q<\infty$, $q\ne2$. Set
\[
 \alpha=\tfrac12 b(q),\qquad \beta=\tfrac q2,\qquad
 \lambda=\alpha/\beta .
\]
Define
\begin{equation}\label{eq:min}
 H_q(z)=\inf_{R>0}
 \left\{\lambda R^{-\beta}|R+z|^{2\beta}+1-\lambda-R^\alpha\right\}.
\end{equation}
The function $H_q$ is smooth in $q,z$ on the indicated parameter set, $H_q(0)=0$, and $\Delta H_q(z)>0$ for $z\ne0$. For $u,v\in\C$,
\begin{equation}\label{eq:L}
 L_q(u,v)=\lambda|u+\bar v|^q+1-\lambda-|u|^{b(q)}-H_q(uv)\ge0 .
\end{equation}
For every compact interval $I\subset(1,2)$ there are $c_I,C_I>0$ such that, for $q\in I$ and $z\in\C$,
\begin{align}
 \Delta H_q(z)&\ge c_I |z|^2(1+|z|^2)^{(\beta-4)/2},\label{eq:largelap}\\
 H_q(z)&\le C_I(1+|z|^\beta). \label{eq:largeH}
\end{align}
\end{lemma}

\begin{proof}
Write $R=e^t$ and let $F(t,z)$ be the expression in braces in \eqref{eq:min}. We have $\alpha\beta=2\beta-1$, $0<\alpha<\beta$. At $z=0$ the unique minimum is attained at $t=0$ and is zero, as follows from $F_t(t,0)=\alpha(e^{\beta t}-e^{\alpha t})$. For $z\ne0$ the function tends to infinity at both ends of the real $t$-axis. At $R+z=0$ its $t$-derivative is $-\alpha R^\alpha$, since $2\beta>1$. At other points, put
\[
 U=R+z,\qquad D=R^2-|z|^2,\qquad A=\alpha R^{-\beta}|U|^{2\beta-2}.
\]
Then $F_t=AD-\alpha R^\alpha$. Every stationary point satisfies $R>|z|$. With the convention $4\partial_z\partial_{\bar z}=\Delta$, at such a point we have
\begin{align*}
 F_{tt}&=A\left(2R^2-(\alpha+1)D+(\beta-1)D^2/|U|^2\right),\\
 F_{z\bar z}&=\beta A,\qquad
 F_{tz}=A\left((\beta-1)D/U-\bar z\right).
\end{align*}
Indeed, $2\Rea(R/U)=1+D/|U|^2$. Using also $2\Rea(z/U)=1-D/|U|^2$ gives
\begin{equation}\label{eq:det}
\begin{aligned}
 A^{-2}\big(F_{tt}F_{z\bar z}-|F_{tz}|^2\big)
 &= (2\beta-1-\alpha\beta)D+(2\beta-1)|z|^2\\
 &=\alpha\beta|z|^2 .
\end{aligned}
\end{equation}
For $z\ne0$ this implies $F_{tt}>0$ at each stationary point. There can be only one, since two strict local minima would require an intervening stationary maximum. At $z=0$ the value of $F_{tt}$ at the minimum is $\alpha(\beta-\alpha)>0$. The implicit function theorem now applies jointly in the real variables $q,\Rea z,\Ima z$. Differentiating the minimum yields
\begin{equation}\label{eq:Hlap}
 \tfrac14\Delta H_q(z)=
 F_{z\bar z}-\frac{|F_{tz}|^2}{F_{tt}}
 =\frac{A^2\alpha\beta|z|^2}{F_{tt}} .
\end{equation}
For $u\ne0$ we have $\big||u|^2+uv\big|=|u|\,|u+\bar v|$. Substitution of $R=|u|^2$ into \eqref{eq:min} proves \eqref{eq:L} in this case. The other case follows from $H_q(0)=0$.

We now prove the uniform estimate \eqref{eq:largelap}. On any bounded disk the coefficient of $|z|^2$ in \eqref{eq:Hlap} is positive and continuous, including at zero. For large $|z|$, the minimizing radius satisfies $|z|<R<2|z|$ uniformly for $q\in I$. Indeed, $R\ge2|z|$ would imply $AD\ge c R^\beta$ and $AD=\alpha R^\alpha$, whereas $\beta-\alpha$ is bounded away from zero. Since $\beta<1$ and $|U|\le2R$,
\[
 A\ge c R^{\beta-2},\qquad 0<F_{tt}\le 2AR^2 .
\]
Equation~\eqref{eq:Hlap} gives $\Delta H_q(z)\ge c|z|^{\beta-2}$ for large $|z|$. This proves \eqref{eq:largelap}. For \eqref{eq:largeH}, take $R=|z|$ when $z\ne0$.
\end{proof}

\subsection{Deficits and tails}

For $1<q<\infty$, $q\ne2$, $\norm{f}_q=1$ and any coordinate $j$, put
\begin{equation}\label{eq:single}
 u=R_j f,\qquad v=\overline{f-R_jf},\qquad w=uv,\qquad
 D_j=1-\E |u|^{b(q)} .
\end{equation}
On every $j$-slice, $w$ is an analytic polynomial vanishing at zero. Hence
\begin{equation}\label{eq:split}
 D_j=\E L_q(u,v)+\E H_q(w),\qquad
 \E L_q(u,v)\ge0,\quad \E H_q(w)\ge0 .
\end{equation}
The identity follows by integrating \eqref{eq:L} and using $\E|f|^q=1$. The last inequality follows by applying the sub-mean inequality to $H_q\circ w$ on the slices and using $H_q(0)=0$. This proves $M_{b(q)}(R_j f)\le M_q(f)$ by homogeneity. For $q=2$ use orthogonality and for $q=\infty$ use
\begin{equation}\label{eq:square}
 \|R_j f\|_4^4+\|f-R_j f\|_4^4
 =\|f(2R_j f-f)\|_2^2\le\|f\|_\infty^2\|f\|_2^2 ,
\end{equation}
as in \cite[Theorem~1]{MS} and \cite{BLS}. Indeed $(R_j f)^2$ and $(f-R_j f)^2$ have disjoint Fourier supports, and $2R_j-I$ is an $L^2$ isometry. See also \cite[Eq.~(2)]{Brevig} for orthogonality at general integer powers. Each finite-exponent assertion passes from polynomials to $L^q$ by boundedness at $q$ and monotonicity of the means. Formula~\eqref{eq:square} extends by $L^4$ approximation for the identity and the $L^2$ isometry of $2R_j-I$ for the inequality.

For $1\le m\le d$ and $q_0(m)<t\le\infty$, applying these estimates successively gives
\begin{equation}\label{eq:iteration}
 M_{a_m(t)}(R_{j_m}\cdots R_{j_1}f)\le M_t(f)
\end{equation}
for any $m$ distinct coordinates, as in \cite[Lemma~10]{BLS}. Indeed $a_m=b\circ a_{m-1}$ for $m\ge2$. Since $b$ is increasing, $b(q_0(k))=q_0(k-1)$ for $k\ge2$, and $q_0(1)=1$, every input exponent in the iteration exceeds one. We use \eqref{eq:iteration} only with positive final exponent, even at the proposed threshold for the minimal admissible input.

\begin{lemma}[One-coordinate tails]\label{lem:tails}
Let $q$ vary in a compact interval $I$ contained in either $(1,2)$ or $(2,\infty)$. With the notation of \eqref{eq:single}, set $Z=\big||f|-1\big|+|v|$. For each $\tau>0$,
\begin{equation}
 m_d\{Z>\tau\}\le C_{I,\tau}D_j . \label{eq:weak}
\end{equation}
If $I\subset(1,2)$, then
\begin{equation}
 \int_{\{Z>\tau\}}(1+|f|^q+|v|^q)\,\dd m_d
 \le C_{I,\tau}D_j .\label{eq:strong}
\end{equation}
\end{lemma}

\begin{proof}
For $\nu\in[0,1]$ define the smooth radial function
\begin{equation}\label{eq:radial}
 B_\nu(z)=|z|^4(1+|z|^2)^{\nu/2-2}.
\end{equation}
Writing $x=|z|^2$, $s=x/(1+x)$ and $a=\nu/2-2$, we obtain
\[
 \Delta B_\nu(z)=4x(1+x)^a
     \left(4+5as+a(a-1)s^2\right)\le16x(1+x)^a .
\]
Indeed $a<0$ and $5+(a-1)s>0$. For $\nu=0$ the expression in parentheses is $2(1-s)(2-3s)$, so $\Delta B_0\le0$ when $x\ge2$. On $x\le2$, \eqref{eq:Hlap} gives $\Delta H_q(z)\ge c_I x$. Consequently $H_q-c B_0$ is subharmonic for some $c>0$ independent of $q\in I$. It vanishes at zero. Apply the sub-mean inequality to $(H_q-c B_0)\circ w$ on each slice, and use \eqref{eq:split}. For each $\delta>0$ this yields
\begin{equation}\label{eq:cut}
 c\left(\frac{\delta^2}{1+\delta^2}\right)^2
 m_d\{|w|\ge\delta\}\le c\E B_0(w)\le\E H_q(w)\le D_j .
\end{equation}

We claim that $Z>\tau$ implies either $|uv|\ge\delta$ or $L_q(u,v)\ge c$ for some $\delta,c>0$ depending only on $I,\tau$. Otherwise there is a sequence with $|uv|\to0$ and $L_q(u,v)\to0$. If $|u|$ tends to infinity along a subsequence, then $v\to0$ and \eqref{eq:L} diverges, since $\inf_I(q-b(q))>0$. If $u$ stays bounded, \eqref{eq:L} bounds $v$ as well. Passing to a convergent subsequence, we obtain $uv=0$ and $L_q(u,v)=0$. The case $u=0$ is impossible since $\lambda<1$. With $v=0$, the equality $\lambda|u|^q+1-\lambda=|u|^{b(q)}$ forces $|u|=1$ by strict concavity of $x^\lambda$. This contradicts $Z\ge\tau$ in the limit. Equations~\eqref{eq:split} and \eqref{eq:cut} prove \eqref{eq:weak}.

Now suppose $I\subset(1,2)$. The Laplacian bound above with $\nu=\beta=q/2$, together with \eqref{eq:largelap}, makes $H_q-c B_\beta$ subharmonic for a uniform $c>0$. For $|z|\ge1$,
\[
 B_\beta(z)=\left(\frac{|z|^2}{1+|z|^2}\right)^2
             (1+|z|^2)^{\beta/2}\ge\tfrac14|z|^\beta.
\]
The same sub-mean argument gives
\begin{equation}\label{eq:producttail}
 \int_{\{|w|\ge1\}} |w|^{q/2}\,\dd m_d\le C_I D_j.
\end{equation}
Since $f=u+\bar v$ and $\min(|u|,|v|)\le\sqrt{|w|}$, both $|u|$ and $|v|$ are bounded by $|f|+\sqrt{|w|}$. It follows from \eqref{eq:L} and \eqref{eq:largeH} that
\[
 |f|^q+|v|^q\le C_I\big(1+L_q(u,v)+|w|^{q/2}\big).
\]
Here we absorbed the term $C|f|^{b(q)}$ into $\lambda |f|^q$ up to a uniform additive constant. Integrate on $\{Z>\tau\}$, and use \eqref{eq:weak}, \eqref{eq:split} and \eqref{eq:producttail}.
\end{proof}

\section{Cancellation below the quadratic exponent}\label{sec:cancellation}

For the rest of this section let $I\subset(1,2)$ be a compact interval, take $q\in I$, and let $f$ be a trigonometric polynomial with $\norm{f}_q=1$. Use the notation
\begin{equation}\label{eq:variables}
\begin{gathered}
 g=Pf,\qquad h=f-g,\qquad h_j=(I_{\rm op}-R_j)f,\qquad
 k_j=R_1\cdots R_{j-1}h_j,\\
 h=\sum_{j=1}^d k_j,\qquad
 \defct=\sum_{j=1}^d D_j,\qquad \rho_q(t)=\min(t^2,t^q)\quad(t\ge0),\\
 X_f=\big||f|-1\big|,\qquad X_g=\big||g|-1\big|,\qquad
 \en=\E\big[\rho_q(X_f)+\rho_q(|h|)\big].
\end{gathered}
\end{equation}
Here $I_{\rm op}$ is the identity and an empty product acts as the identity. The sum for $h$ is obtained by telescoping the partial products of the $R_j$. We use a quadratic cost for small deviations and a $q$-power cost for large ones. Constants in this section are uniform for $q\in I$ and may depend on $I,d$.

\subsection{Transferring the tail estimates}

\begin{lemma}\label{lem:modular}
For $Y$ equal to any of $X_f,X_g,|h|,|h_j|,|k_j|$,
\begin{equation}\label{eq:modbound}
 \E \rho_q(Y)\le C\en .
\end{equation}
For every $0<\tau<1/4$ let $B$ be the set where $X_f,X_g,|h|$ and every $|k_j|$ are at most $\tau$. Put
\[
 \mathcal B=\int_{B^c}
 \left(1+|f|^q+|g|^q+|h|^q+\sum_{j=1}^d|k_j|^q\right)\dd m_d.
\]
For each $\sigma>0$,
\begin{equation}\label{eq:smallbad}
 \mathcal B\le\sigma\en+C_{\tau,\sigma}\defct .
\end{equation}
Moreover, with constants independent of $\tau$,
\begin{equation}\label{eq:good}
  \int_B(X_g^2+|h|^2)\,\dd m_d\le C\en,\qquad
  \en\le C\int_B(X_g^2+|h|^2)\,\dd m_d+\mathcal B .
\end{equation}
\end{lemma}

\begin{proof}
The functions $\rho_q$ are increasing and $\rho_q(ct)\le c^2\rho_q(t)$ for $c\ge1$. This gives subadditivity up to a constant for a fixed number of summands. For a product $T$ of distinct $R_j$, or the complement of one such projection, splitting $v$ at $|v|=1$ gives
\begin{equation}\label{eq:splitmod}
 \E\rho_q(|Tv|)\le C\left(
   \|T(v\ind_{|v|\le1})\|_2^2+
   \|T(v\ind_{|v|>1})\|_q^q\right)\le C'\E\rho_q(|v|).
\end{equation}
Apply this to $h_j=(I_{\rm op}-R_j)h$ and then to $k_j$. The bound for $X_g$ follows from $X_g\le X_f+|h|$.

Lemma~\ref{lem:tails} bounds the integral of $|h_j|^q$ over $|h_j|>\delta$ by $C_\delta\defct$ for every $\delta>0$. We transfer this assertion with a small error to $k_j$. Split $h_j=v_0+v_1$ at $|h_j|=\delta<1$, where $v_0$ is the small part. With $T=R_1\cdots R_{j-1}$, \eqref{eq:modbound} gives
\[
 \|Tv_0\|_4^4\le C\delta^2\en,\qquad
 \|Tv_1\|_q^q\le C_\delta\defct .
\]
On $|k_j|>\eta$ the larger of $|Tv_0|,|Tv_1|$ exceeds $\eta/2$ and controls $|k_j|$ up to a factor two. Thus for fixed $\eta>0$,
\begin{equation}\label{eq:split4}
 \int_{|k_j|>\eta}|k_j|^q\,\dd m_d
 \le C_\eta\delta^2\en+C_{\eta,\delta}\defct .
\end{equation}
Take $\eta=\tau/(d+1)$. Outside $B$, at least one of $X_f,|k_1|, \ldots,|k_d|$ exceeds $\eta$. Also $|g|\le1+X_f+\sum|k_j|$. The integrand defining $\mathcal B$ is bounded on $B^c$ by $C_\eta$ times the sum of the $q$-powers of those terms exceeding $\eta$. Apply \eqref{eq:strong} and \eqref{eq:split4}, and choose $\delta$ sufficiently small for \eqref{eq:smallbad}.

On $B$ the costs for $X_g$ and $|h|$ in \eqref{eq:modbound} are quadratic. Conversely, $X_f\le X_g+|h|$ on $B$, and on $B^c$ one has $\rho_q(X_f)\le 1+|f|^q$ and $\rho_q(|h|)\le|h|^q$. This proves \eqref{eq:good}.
\end{proof}

\subsection{Why a truncated cross term is small}

For polynomials the integral of $\bar h g$ vanishes on the whole torus. The integral on $B^c$ need not be controlled by the product of two $L^q$ estimates when $q<2$. The following lemma uses analyticity in one variable to replace that product estimate.

\begin{lemma}\label{lem:cancel}
With $B$ as in Lemma~\ref{lem:modular},
\begin{equation}\label{eq:cross}
 \left|\int_B\bar h g\,\dd m_d\right|
 \le C\left(\sqrt{\en\mathcal B}+\mathcal B\right).
\end{equation}
\end{lemma}
\begin{proof}
Fix $j$ and set $W=\overline{k_j}g$. In variable $j$ the frequencies of $k_j$ are strictly negative and those of $g$ nonnegative. Thus $W$ is an analytic polynomial in that variable with zero constant term. On $B$ we have $|W|\le\tau(1+\tau)<1$. Moreover,
\begin{equation}\label{eq:W}
 \int_B|W|^2\,\dd m_d\le C\en,\qquad
 \int_{B^c}|W|^{q/2}\,\dd m_d\le\mathcal B .
\end{equation}
The first bound follows from $|g|\le 1+\tau$ on $B$ and \eqref{eq:modbound} for $|k_j|$. The second uses $2|k_jg|^{q/2}\le|k_j|^q+|g|^q$.

For $z\in\C$ set
\[
 \Phi(z)=\min\big\{|z|^2-\Rea z,\ \log(1+|z|)\big\}.
\]
Then $\log|1-z|\le\Phi(z)$. The quadratic bound follows by applying $\log t\le t-1$ to $t=|1-z|^2$ and dividing by two. The other bound is the triangle inequality. For any $\zeta\in\C$, Jensen's formula applied on a $j$-slice to $1-\zeta W$ gives
\[
 0\le \int_{\T}\log|1-\zeta W|\,\dd m_1
 \le \int_{\T}\Phi(\zeta W)\,\dd m_1 .
\]
The first integral exists even if there are zeros on the circle, since the polynomial has constant term one. The last integrand is continuous on the whole torus, so integration over the remaining coordinates gives $\E\Phi(\zeta W)\ge0$.

Write $A=\int_B W\,\dd m_d$. For $0<r\le1$ choose $|\zeta|=r$ so that $\Rea(\zeta A)=r|A|$. Use the quadratic bound on $B$ and the logarithmic one on $B^c$. By \eqref{eq:W},
\[
 r|A|\le r^2\int_B |W|^2\,\dd m_d
       +\int_{B^c}\log(1+r|W|)\,\dd m_d
 \le C(r^2\en+\mathcal B).
\]
Here $\log(1+t)\le C t^{q/2}$ for $t\ge0$ uniformly in $q\in I$. If $\en\mathcal B>0$, take $r=\min(1,\sqrt{\mathcal B/\en})$. For $\mathcal B=0$ let $r$ tend to zero, and for $\en=0$ take $r=1$. Summing the resulting estimates over $j$ gives \eqref{eq:cross}.
\end{proof}

\section{A strict improvement on the lower side of two}\label{sec:low}

For $s>0$ and $t\ge0$ set
\[
 J_s(t)=\frac{t^s-1}{s}.
\]
The normalization fixes $J_s(1)=0$ and $J_s'(1)=1$ for every $s$. Thus varying $s$ has only a second-order effect near $1$. This observation will let us change the exponent after the first coordinate projection at a cost proportional to $\en$.

\begin{proposition}[Quadratic estimate]\label{prop:quad}
Let $I$ be a compact interval in $(4/3,2)$ and $\gamma>0$. For $q\in I$ and $0<p\le 4-q'-\gamma$ one has
\begin{equation}\label{eq:quadratic}
 \E J_p(|g|)\le -c\en+C\defct ,
\end{equation}
where $c>0$ and $C<\infty$ depend only on $I,d,\gamma$. All notation and the normalization $\norm{f}_q=1$ are as in \eqref{eq:variables}.
\end{proposition}

\begin{proof}
Write $I_p=\E[J_p(|g|)-J_q(|f|)]=\E J_p(|g|)$. We have $p<q$ since $q+q'-4\ge0$. The contribution of $B^c$ to $I_p$ is bounded above by $C\mathcal B$, uniformly as $p\downarrow0$. In fact, $J_q\ge-1/q$, $J_p(t)\le0$ for $t\le1$, and $J_p(t)\le J_q(t)$ for $t>1$, by comparison of the integrals of $x^{p-1}$ and $x^{q-1}$ from $1$ to $t$.

On $B$ set $x=|g|-1$ and $y=|f|-|g|$. We have the exact identity $|f|-1=x+y$ and the reverse triangle inequality gives $|y|\le|h|$. For $0<s\le2$ and $|t-1|\le\tau$ we have
\[
 2J_s(t)=t^2-1+(s-2)(t-1)^2+O\big(\tau(t-1)^2\big)
\]
with an absolute constant. Indeed $J_s'''(t)=(s-1)(s-2)t^{s-3}$ is uniformly bounded here. Substitution using $|f|^2=|g|^2+2\Rea(\bar h g)+|h|^2$ yields
\begin{align}
 2I_p&\le\int_B\left[(p-2)x^2+(2-q)(x+y)^2-|h|^2\right]\dd m_d
 \notag\\
 &\quad+2\left|\int_B\bar h g\,\dd m_d\right|
       +C\tau\en+C\mathcal B .\label{eq:localform}
\end{align}
Here we used the first estimate in \eqref{eq:good} to bound the integrated Taylor errors.

Completing the square gives the identity
\begin{align}
 &(p-2)x^2+(2-q)(x+y)^2-|h|^2 \notag\\
 &\qquad=(p+q'-4)x^2
 -(q-1)\left(y+\frac{q-2}{q-1}x\right)^2
 -\big(|h|^2-y^2\big).\label{eq:threshold}
\end{align}
The right side is at most $-c_0(x^2+|h|^2)$ for some $c_0>0$ uniform in the stated range. Indeed the linear change in the first two squares has uniformly bounded inverse for $q\in I$, and $|h|^2-y^2\ge0$. Apply \eqref{eq:good} and Lemma~\ref{lem:cancel} to obtain
\[
 2I_p\le -c_1\en +C_1\tau\en+
           C_2\sqrt{\en\mathcal B}+C_3\mathcal B .
\]
Choose $\tau$ so that $C_1\tau\le c_1/4$ and apply Young's inequality to absorb another $c_1\en/4$. Finally apply \eqref{eq:smallbad} with $\sigma$ small enough to absorb the remaining multiple of $\sigma\en$. This proves \eqref{eq:quadratic}.
\end{proof}

\subsection{Changing only the intermediate exponent}

\begin{lemma}\label{lem:opposite}
Fix $s\in(4/3,2)$ and $d\ge3$. Suppose $q$ is sufficiently close to $s$ and $t$ is sufficiently close to $b(s)$, with $t>q_0(d-1)$. Put $p=a_{d-1}(t)$. For normalized polynomials,
\begin{equation}\label{eq:opposite}
 \E J_p(|g|)\le -c_2\defct+C_2 |t-b(q)|\en
\end{equation}
with constants uniform in these neighborhoods.
\end{lemma}

\begin{proof}
Since $1<b(s)<s$, after shrinking the neighborhoods all $r$ between $t$ and $b(q)$ stay bounded away from zero and satisfy $r\le q-\delta$ for a fixed $\delta>0$. In particular
\begin{equation}\label{eq:parameter}
 |\partial_r J_r(y)|\le C\rho_q(|y-1|),\qquad y\ge0 .
\end{equation}
For $1/2\le y\le3/2$ this follows by Taylor expansion in $y$, since $J_r(1)=0$ and $J_r'(1)=1$. For $0\le y<1/2$ the derivative is uniformly bounded. For $y>3/2$ use $y^r\log y\le C_\delta y^q$.

Fix $j$ and write $u=R_j f$. By applying \eqref{eq:iteration} to the other $d-1$ coordinates, $M_p(g)\le M_t(u)$. As $0<p\le t$, concavity of $x^{p/t}$ and its tangent at $1$ give
\[
 \E J_p(|g|)\le \frac{(\E|u|^t)^{p/t}-1}{p}
           \le\frac{\E|u|^t-1}{t}=\E J_t(|u|).
\]
Since $\big||u|-1\big|\le X_f+|h_j|$, equations \eqref{eq:parameter} and \eqref{eq:modbound} imply
\[
 \E J_t(|u|)\le -\frac{D_j}{b(q)}
                       + C|t-b(q)|\en .
\]
Averaging over $j$ proves \eqref{eq:opposite}.
\end{proof}

\begin{theorem}\label{thm:low}
Fix $d\ge3$ and $q_0(d)\le s<2$. There are a neighborhood $V$ of $s$, a fixed $p_+>a_d(s)$ with $p_+<\inf V$, and $\kappa>0$ such that for all $q\in V$ and all trigonometric polynomials $f$ with $\norm{f}_q=1$,
\begin{equation}\label{eq:coercive}
 \frac{1-\E|Pf|^{p_+}}{p_+}
 \ \ge\ \kappa\,\E\left[
   \rho_q\big(\big||f|-1\big|\big)+\rho_q(|f-Pf|)\right].
\end{equation}
In particular $\norm{Pf}_{p_+}\le\norm f_q$ for every $f\in L^q(\T^d)$ and $q\in V$.
\end{theorem}

\begin{proof}
Here $q_0(d)\ge3/2$. At the pair $(q,t)=(s,b(s))$,
\[
 b(s)\ge q_0(d-1),\qquad
 a_{d-1}(b(s))=a_d(s)<4-s'.
\]
The strict inequality is \eqref{eq:slack}. Fix $\gamma=(4-s'-a_d(s))/2>0$. For $q$ in a sufficiently small closed interval $I\subset(4/3,2)$ about $s$, and $t>b(s)$ sufficiently close to $b(s)$, we have
\[
 0<p=a_{d-1}(t)\le4-q'-\gamma,\qquad p<\inf I .
\]
The constraints can be met even for $s=q_0(d)$, when $a_d(s)=0$. The constants in Proposition~\ref{prop:quad} and Lemma~\ref{lem:opposite} are now uniform.

Take a convex combination of \eqref{eq:quadratic} and \eqref{eq:opposite} with weights $\theta$ and $1-\theta$. First fix $0<\theta<1$ so small that $\theta C-(1-\theta)c_2\le0$. We obtain
\[
 \E J_p(|g|)\le
 \big[-\theta c+(1-\theta)C_2|t-b(q)|\big]\en .
\]
Next fix $t>b(s)$ sufficiently close to $b(s)$, and then restrict $q$ to an open interval $V\subset I$ about $s$ so that the bracket is at most $-\theta c/2$. With $p_+=a_{d-1}(t)$, strict monotonicity of $a_{d-1}$ gives $p_+>a_d(s)$. This proves \eqref{eq:coercive}. Homogeneity and approximation in $L^q$ give the asserted contraction. Indeed convergence in $L^q$ gives convergence of the projected functions in $L^q$, hence convergence of their $p_+$-means also when $p_+<1$.
\end{proof}

\begin{remark}
At $s=q_0(d)$ the intermediate exponent $b(s)=2(d-1)/d$ is strictly larger than one. This is why we can change the exponent in \eqref{eq:parameter} without differentiating a geometric mean at functions with zeros. Once \eqref{eq:coercive} holds for a positive $p_+$, monotonicity gives the geometric-mean assertion directly.
\end{remark}

\section{Duality and the higher-dimensional conjecture}\label{sec:dual}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $q_0(d)\le q<2$, take $s=q$ in Theorem~\ref{thm:low} and choose $q_-\in V$ with $q_-<q$. This gives \eqref{eq:rect}.

For $2<q\le\infty$, put $a=a_d(q)$ and $s=a'=a/(a-1)$. The identities
\begin{equation}\label{eq:dualitycurve}
 s=\frac{2(d+1)q-4d}{(d+2)q-2(d+1)}
 \ge\frac{2(d+1)}{d+2},\qquad s<2,\qquad a_d(s)=q'
\end{equation}
follow by substitution into \eqref{eq:curve}. At $q=\infty$ we interpret the fraction by its limit and take $q'=1$. The lower endpoint in \eqref{eq:dualitycurve} exceeds $q_0(d)$. By the first part there are exponents
\[
 1\le q'<v<u<s,\qquad
 \norm{P\phi}_v\le\norm{\phi}_u .
\]
For trigonometric polynomials $f,\phi$ the Fourier multiplier is self-adjoint with respect to the integral pairing. Hence
\[
 |\langle Pf,\phi\rangle|=
 |\langle f,P\phi\rangle|
 \le \|f\|_{v'}\|\phi\|_u .
\]
By ordinary Banach space duality and density, $\norm{Pf}_{u'}\le\norm f_{v'}$. Since $a<u'<v'<q$, we obtain \eqref{eq:rect}. This uses duality only at exponents strictly between one and infinity, including when the starting $q$ was infinite. The two assertions about the critical exponents follow from monotonicity. More explicitly, the choice at $q=q_0(d)$ gives $u<q_0(d)$ and $v>0$ with
\[
 M_0(Pf)\le M_v(Pf)\le M_u(f)\le M_t(f)
 \qquad (u\le t\le q_0(d),\ f\in L^t).
\]
Thus the admissible region extends across the proposed left endpoint.
\end{proof}

For instance, $d=3$ and $q=4$ correspond to $s=5/3$ and $a_3(s)=4/3$. Theorem~\ref{thm:low} gives a contraction with $u<5/3$ and $v>4/3$. Duality gives an input exponent $v'<4$ and an output exponent $u'>5/2$.

\begin{corollary}\label{cor:eq}
For $d\ge3$ and $q\in[q_0(d),\infty]\setminus\{2\}$, a nonzero $f\in L^q$ satisfies $M_{a_d(q)}(Pf)=M_q(f)$ if and only if $f$ is a constant multiple of an inner function on the polydisc. This includes $q=q_0(d)$.
\end{corollary}
\begin{proof}
Equality forces equality throughout
\[
 M_{a_d(q)}(Pf)\le M_{p_+}(Pf)\le M_{q_-}(f)\le M_q(f).
\]
Both $|f|$ and $|Pf|$ are therefore constant almost everywhere, with the same value. This follows from strictness of the power means, including the geometric and supremum endpoints. Now $f\in L^2$, and $\|Pf\|_2=\|f\|_2$. Orthogonality gives $Pf=f$. Divide $f$ by its constant modulus. The resulting function has norm one in $L^\infty$ and Fourier support in $\N_0^d$. Its product Poisson integral is bounded by one and is holomorphic, as is seen by expanding the Poisson kernels on compact subsets of the polydisc. Its radial boundary values agree almost everywhere with the normalized $f$, so it is inner. Conversely, a constant multiple of an inner function has constant boundary modulus and is fixed by $P$.
\end{proof}
For $q>q_0(d)$, $q\ne 2$, the conclusion is the classification in \cite[Theorem~2]{CM}. At $q=q_0(d)$ the argument above uses the newly obtained pair with strictly positive output exponent.

\subsection{The two-variable upper bound}\label{sec:upper}

For completeness we give a finite Fourier version of the obstruction of Brevig, Llinares and Seip~\cite[Theorem~3]{BLS}. It works at the geometric mean and at the supremum norm. The calculation also identifies the threshold in \eqref{eq:threshold}.

\begin{proof}[Proof of Corollary~\ref{cor:range}]
It suffices to work on $\T^2$, since adjoining unused coordinates changes neither the means nor the projection. Write $z_j=e^{\iu\theta_j}$ and put
\[
 Z=z_1z_2,\quad w=z_1\bar z_2,\quad
 Y=2\sin(\theta_1-\theta_2),\quad S=Y^2,\quad T=S-2 .
\]
Then $\iu Y=w-w^{-1}$, $T=-(w^2+w^{-2})$ and $T^2-2=w^4+w^{-4}$. In particular,
\[
 0\le S\le4,\quad \E S=2,\quad \E S^2=6,\quad
 \E T=0,\quad \E T^2=2 .
\]
For $x>0$ and real $k,l$ consider the polynomial
\begin{equation}\label{eq:witness}
 F_{k,l}=Z\big(1+\iu\sqrt{x}\,Y+kxT+lx^2(T^2-2)\big).
\end{equation}
The monomial $Zw^n=z_1^{1+n}z_2^{1-n}$ survives the projection precisely when $-1\le n\le1$. Consequently
\[
 PF_{k,l}=G=Z(1+\iu\sqrt{x}\,Y),\qquad |G|^2=1+xS .
\]
For fixed $p>0$, expansion of $(\E(1+xS)^{p/2})^{1/p}$ gives
\begin{equation}\label{eq:outmean}
 M_p(G)=1+x+\frac{p-4}{4}x^2+O_p(x^3).
\end{equation}
The same formula holds at $p=0$ since $\log M_0(G)=\tfrac12\E\log(1+xS)=x-\tfrac32 x^2+O(x^3)$.

Suppose first that $1<q<\infty$. Take $l=0$. The identity
\[
 |F_{k,0}|^2=1+x\big(2+(2k+1)T\big)+k^2x^2T^2
\]
gives, after raising to $q/2$, averaging, and taking the $q$th root,
\[
 M_q(F_{k,0})=1+x+
 \left(k^2+\frac{q-2}{4}(2k+1)^2-\frac12\right)x^2+O_{q,k}(x^3).
\]
To see the coefficient, the linear perturbation of the squared modulus has mean $2$ and second moment $4+2(2k+1)^2$. The coefficient is minimized at $k=(2-q)/(2(q-1))$, with minimum $-q'/4$.

For $q=\infty$ take $k=-1/2$ and $l=-1/8$. Squaring the modulus in \eqref{eq:witness} now gives
\[
 |F_{k,l}|^2=1+2x+\tfrac12x^2+O(x^3)
\]
uniformly on $\T^2$. Thus $M_\infty(F_{k,l})=1+x-x^2/4+O(x^3)$, in agreement with the convention $\infty'=1$. All remainders above are uniform in the angular variables for the fixed exponents, since $S$ is bounded and the squared moduli stay near one.

With these choices of $k,l$, we have for every fixed $p\ge0$
\begin{equation}\label{eq:fourth}
 M_p(PF_{k,l})-M_q(F_{k,l})
       =\frac{p+q'-4}{4}\,x^2+O_{p,q}(x^3).
\end{equation}
This rules out $p>4-q'$. If $1<q<4/3$, it rules out even $p=0$. A witness for any one such $q$ also excludes $q=1$ by monotonicity of the input means. The result follows from Theorem~\ref{thm:main}.
\end{proof}

For $d=2$ the upper bound $4-q'$ coincides with $a_2(q)$. For $d\ge3$, the two bounds in Corollary~\ref{cor:range} leave a nonempty interval at every $q\ne2$ in its range. In particular, our estimates do not decide whether $\crit_3(4)=8/3$.

\section*{Formal verification}

We have formalized Theorem~\ref{thm:main}, the local estimate \eqref{eq:coercive}, the bounds in Corollary~\ref{cor:range} and the direct argument in Appendix~\ref{app:four} in Lean~4.28.0 with Mathlib~v4.28.0. The formal projection is characterized by all its Fourier coefficients on the product of unit circles with probability Haar measure. The formal version of Corollary~\ref{cor:eq} uses the boundary characterization by constant modulus and Fourier support in $\N_0^d$.

The declarations are in the \texttt{Riesz} namespace. The main result is \texttt{strict\_rectangles}, and the three bounds in \eqref{eq:three} are collected in \texttt{three\_ranges}. The declaration \nolinkurl{Appendix.direct_three_four} gives the second proof for input four on $\T^3$. The formal argument establishes the estimates on polynomials before extending the operator by density. For example, at $1<q<2$ the bound at the same exponent follows from \eqref{eq:strong} with $\tau=1$ and homogeneity. The two proofs of the three-dimensional assertion share the scalar minorant and the Fourier analysis of the coordinate projections. The direct proof does not use Theorem~\ref{thm:low}.

\appendix
\section{A direct proof for the three-torus at input exponent four} \label{app:four}

We give a second proof that $\crit_3(4)>5/2$. It uses the weak tail bound \eqref{eq:weak} at $q=4$ and the one-coordinate contractions at input exponents $4,3,8/3$. It avoids the strong tail bound \eqref{eq:strong}, the truncated cancellation estimate and the duality argument of Section~\ref{sec:dual}.

Let $f$ be a trigonometric polynomial on $\T^3$ with $M_4(f)=1$. Write $g=Pf$, $h_j=f-R_j f$ and set
\begin{equation}\label{eq:ED}
 E=1-\E |g|^2,\qquad D=1-\E |g|^{5/2},\qquad X=\big||g|-1\big|.
\end{equation}
Orthogonality gives
\[
 E=1-\E|f|^2+\E|f-g|^2\ge0,\qquad
 \E|h_j|^2\le E .
\]
The latter bound follows from inclusion of the Fourier supports of the discarded terms. Since each $j$ can come first in $4\to3\to8/3\to5/2$, we have $M_{5/2}(g)\le M_3(R_j f)\le1$. Thus $D\ge0$ and
\begin{equation}\label{eq:appD}
 0\le D_j=1-\E|R_j f|^3
 \le 1-(1-D)^{6/5}\le\tfrac65D .
\end{equation}
We will show that $E\le A D$ with a constant independent of $f$. This is enough to increase the output exponent by interpolation of moments.

\subsection{Second and fourth moments}

First,
\[
 \E(|f|^2-1)^2=2(1-\E|f|^2)\le2E .
\]
This bounds both the second and fourth moments of $X_f=\big||f|-1\big|$ by $2E$. For a fixed $j$ put $u=R_j f$, $h=h_j$, $U=|u|^2$, $V=|h|^2$ and $F=|f|^2$. The square orthogonality used in \eqref{eq:square} gives $\E(U^2+V^2)=\E(F|u-h|^2)$. By the parallelogram identity, $|u-h|^2=2U+2V-F$. Hence
\[
 \E(U-F)^2+\E V^2=2\E(FV)=2\E V+2\E((F-1)V).
\]
Since $2(F-1)V\le V^2/2+2(F-1)^2$, we obtain the explicit bound
\begin{equation}\label{eq:fourthloss}
 \E |h_j|^4\le12E .
\end{equation}
The dependence on the loss $E$ is essential here. A uniform bound on the $L^4$ operator norm alone would not give \eqref{eq:fourthloss}.

The identity
\begin{equation}\label{eq:telescoping}
 f-g=h_1+R_1h_2+R_1R_2h_3
\end{equation}
and boundedness of the coordinate projections on $L^2$ and $L^4$ give $\E(X^2+X^4)\le C E$, since $X\le X_f+|f-g|$. Using
\[
 |g|^4=2|g|^2-1+(|g|^2-1)^2,\qquad
 (|g|^2-1)^2\le8X^2+2X^4,
\]
we conclude that for a fixed $K>0$,
\begin{equation}\label{eq:appK}
 \E|g|^4\le1+KE .
\end{equation}

\subsection{A third moment with a small coefficient}

For $Y=X_f$ or $Y=|h_j|$, the weak tail bound and \eqref{eq:appD} give $m_3\{Y>\tau\}\le C_\tau D$ for each $\tau>0$. For any $\delta>0$,
\[
 \E Y^3\le\tau\E Y^2+\delta\E Y^4+
          C_\delta\,m_3\{Y>\tau\}.
\]
Indeed $y^3\le\delta y^4+C_\delta$ for all $y\ge0$. The preceding moment bounds and \eqref{eq:telescoping}, this time using boundedness on $L^3$, now imply that for every $\eps>0$ there is a $C_\eps$ such that
\begin{equation}\label{eq:appthird}
 \E X^3\le\eps E+C_\eps D .
\end{equation}
Here one first fixes the operator bounds and then chooses $\tau$ and $\delta$ small enough to obtain the stated coefficient of $E$.

\subsection{Comparison of the losses}

The exponents $5/2$ and $4/3$ arise from the iteration and the conjugate of the input exponent, respectively. We combine their moments by means of the following scalar inequality for $t\ge0$,
\begin{equation}\label{eq:appscalar}
 32t^{5/2}+45t^{4/3}\le 7+70t^2+60|t-1|^3 .
\end{equation}
For a verification, put $a=t^{1/6}$. Then
\[
 32a^{15}+45a^8-7-70a^{12}=(a-1)^3 Q(a),
\]
where
\begin{align*}
 Q(a)={}&7+21a+42a^2+70a^3+105a^4+147a^5+196a^6\\
 &+252a^7+270a^8+250a^9+192a^{10}+96a^{11}+32a^{12}.
\end{align*}
The coefficients of $Q$ are positive and each is at most the corresponding coefficient of $60(1+a+\cdots+a^5)^3$. For $a\le1$ the factorization gives a nonpositive difference. For $a\ge1$ the coefficient bound gives \eqref{eq:appscalar}.

On the other hand, orthogonality and H\"older's inequality give
\[
 1-E=|\E(\bar f g)|\le M_4(f)M_{4/3}(g)=M_{4/3}(g).
\]
It follows that $\E|g|^{4/3}\ge(1-E)^{4/3}\ge1-4E/3$. Integrating \eqref{eq:appscalar} with $t=|g|$ therefore yields
\[
 32(1-D)+45(1-4E/3)\le 7+70(1-E)+60\E X^3,
 \qquad 10E\le32D+60\E X^3 .
\]
By \eqref{eq:appthird} with $\eps=1/12$ we obtain $E\le AD$, where $A=(32+60C_{1/12})/5$. This comparison includes $E=0$.

Finally, let $\theta=(1+KA)^{-1}$ and set $p=(1-\theta)5/2+4\theta$. Since $0<\theta<1$ we have $5/2<p<4$. By the weighted arithmetic-geometric mean inequality,
\begin{align*}
 \E|g|^p
 &\le (1-\theta)\E|g|^{5/2}+\theta\E|g|^4\\
 &\le (1-\theta)(1-D)+\theta(1+KAD)=1 .
\end{align*}
The constants are independent of $f$. Homogeneity and $L^4$ approximation complete the direct proof.

\section*{Declarations}

\textbf{Data and code availability.} No external datasets were used. The Lean~4 source files and instructions for reproducing the formal verification are available at \url{https://github.com/renhu9120/riesz-projection-critical-exponents}.

\textbf{Use of generative AI.} The author used OpenAI tools, including Codex, to search the literature, check proofs and write the Lean formalization. The author takes full responsibility for the mathematical arguments, the formalization, and the final text.


\end{document}